\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,booktabs,microtype}
\usepackage[letterpaper,margin=1in,headheight=15pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{15324A}
\definecolor{sea}{HTML}{086864}
\usepackage[colorlinks,urlcolor=sea,citecolor=sea,linkcolor=sea,pdfauthor={Christopher D. Long},pdftitle={Infinitely many quadratic twists of rank at least five for a fixed elliptic curve}]{hyperref}
\newcommand{\Q}{\mathbb Q}

\newcommand{\Z}{\mathbb Z}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\head}[1]{\par{\large\bfseries\color{ink}#1\par}\smallskip}
\newtheorem{theorem}{Theorem}
\newtheorem{prop}[theorem]{Proposition}
\begin{document}
\thispagestyle{plain}
{\centering\LARGE\bfseries\color{ink}
Infinitely many quadratic twists of rank at least five\\[3pt]
for a fixed elliptic curve\par}
{\centering\large Christopher D. Long\par}
\begin{abstract}
We construct infinitely many negative squarefree integers $d$ for which the curve $dY^2=X(X-120)(X+8)$ has rank at least five over $\mathbb Q$. Five explicit points arise over a genus-one parameter curve. Reduction at six primes certifies their independence on an infinite congruence class without a parity assumption. We compute the generic rank, show that the global root number is always $-1$ in this family, and obtain a genus-three hyperelliptic Jacobian isogenous over $\mathbb Q$ to the cube of the fixed curve.
\end{abstract}

\head{1. The fixed curve}
Write $f(X)=X(X-120)(X+8)$, $E^{(d)}:dY^2=f(X)$ and $E=E^{(1)}$. We take $d$ modulo squares and use smooth projective models throughout.
\begin{theorem}\label{thm}
Infinitely many negative squarefree integers $d$ satisfy
\[
                  \rk E^{(d)}(\Q)\ge 5.
\]
One can take $d=-210k$ with $k>0$ squarefree, $(k,210)=1$, $k\equiv1\bmod 4$, and every prime dividing $k$ split in $\Q(\sqrt{-15})$. All twists so constructed have global root number $-1$.
\end{theorem}
Following Mestre's announcement \cite{Me}, Rubin and Silverberg \cite[\S1, Thms.~3.2 and 5.1]{RS2} give further families with infinitely many twists of rank at least four. Their bound of five assumes parity and a sign condition. We obtain a fifth independent point directly. The heuristic of \cite[\S8.3]{PPVW} predicts finiteness for ranks \emph{strictly above} five in a fixed quadratic twist family. Our lower bound leaves exact ranks open. Both the exact-rank theorem of \cite[Thm.~1.1]{AL} and the genus-one construction of \cite[Thm.~3 and Cor.~4]{DP} give infinitely many $j$-invariants. Here $j=241^3/225$ throughout.

\head{2. The parameter curve}
Let
\[
 H=(x^2-1)(x^2-25)(5x^2+3),\quad
 A=-(9x-19)(x+1),\quad B=-(x-1)(x-5).
\]
Their squareclasses are independent even over $\overline{\Q}(x)$, by taking valuations at $-5$, $19/9$ and then $1$. The field $\Q(x,a,b)$, $a^2=A$, $b^2=B$, has model
\[
 T:\ w^2=(3t^2+1)(5-13t^2),\quad
 x=\frac{1+5t^2}{1+t^2},\quad a=\frac{2w}{1+t^2},\quad b=\frac{4t}{1+t^2}.
\]
Conversely $t=b/(5-x)$ and $w=a(1+t^2)/2$. The quartic has simple roots, so $T$ has genus one. Take $P_*=(29/47,728/2209)\in T(\Q)$ as origin. Retaining $ab$ gives a nonconstant map to
\[
 T_0:\ v^2=z(z+15)(z-13),\qquad z=27-\frac{84}{x+1},\quad v=\frac{42ab}{(x+1)^2}.
\]
At the good primes $11,19$ we count $16,28$ points on $T_0$. Prime-to-$p$ torsion injects on reduction \cite[VII.3.1]{S}. Each prime rules out torsion at the other, so the torsion order divides $4$. The four points killed by $2$ exhaust it. Hence $(-3,24)$ has infinite order. After translation our map is an isogeny. Its dual gives a point of infinite order on $T$ \cite[III.4.8 and III.6.1]{S}.
\newpage
\head{3. Five sections}
Substitution gives
\[
 H=\left(\frac{16t}{(1+t^2)^3}\right)^2D(t),\qquad
 D=-2(3t^2+1)(5t^2+3)(4t^2-t+1)(4t^2+t+1).
\]
All four factors are positive on the real line. No rational point of $T$ has $t=0$ or $t=\infty$, since $5$ and $-39$ are nonsquares. Thus $H<0$ on $T(\Q)$. For each $M$ below let $F_M=HM/q_M^2$, and let $c_M$ be the indicated square root of $M$.
\[
\begin{array}{c|cccc}
 M&1&B&A&AB\\ \hline
 c_M&1&b&a&ab\\
 q_M&1&(x-1)(x-5)&x+1&(x^2-1)(x-5)\\
 \deg F_M&6&4&6&4
\end{array}
\]
The $F_M$ are squarefree. For $i=0,1,2$ write $E_i$ for $v^2=u(u^2+\alpha_i u+\beta_i)$ with
\[
 (\alpha_0,\beta_0)=(-112,-960),\qquad
 (\alpha_1,\beta_1)=(272,14400),\qquad
 (\alpha_2,\beta_2)=(56,1024).
\]
Thus $E_0=E$. On $y^2=F_M$ take $(u,v)=(R,Sy)$ as follows.
\begin{center}
\renewcommand{\arraystretch}{1.65}
\begin{tabular}{cc ll c}
\toprule
$M$&$i$&$R$&$S$&$R'/S$\\\midrule
$1$&0&$5x^2-5$&$5$&$2x$\\
$1$&1&$75/x^2-75$&$75/x^3$&$-2$\\
$B$&2&$512/(x+5)-128$&$512/(x+5)^2$&$-1$\\
$A$&0&$\dfrac{-80(x-3)^2}{(x-1)(x+5)}$&$\dfrac{160(x-3)}{(x-1)^2(x+5)^2}$&$-5x-1$\\
$AB$&2&$72-512/(x+5)$&$-128/(x+5)^2$&$-4$\\
\bottomrule
\end{tabular}
\end{center}
In each row one checks $R(R^2+\alpha_i R+\beta_i)=S^2 F_M$ by clearing denominators. Put $r=R$ and $s=S c_M/q_M$. Then $Hs^2=r(r^2+\alpha_i r+\beta_i)$. The desired points $P_1,\ldots,P_5$ on $HY^2=f(X)$, in row order, are given by
\[
 (X,Y)=
 \begin{cases}
 (r,s)&i=0,\\[2pt]
 \big((r+272+14400/r)/4-8,\ s(1-14400/r^2)/8\big)&i=1,\\[2pt]
 \big(r+56+1024/r,\ s(1-1024/r^2)\big)&i=2.
 \end{cases}
\]
For the last two formulas, the quotient by $(0,0)$ sends $(r,s)$ to $(r+\alpha+\beta/r,s(1-\beta/r^2))$ on the twist with coefficients $(-2\alpha,\alpha^2-4\beta)$. For $i=1$ rescale and translate the quotient as displayed. Substitution checks the target equation. The map preserves infinity and has degree two by its first coordinate, hence is an isogeny \cite[III.4.8]{S}.

For any specialization with $H=d\rho^2$, the change $(X,Y)\mapsto(X,\rho Y)$ gives points on $E^{(d)}$. The next section proves independence by finite reduction. The differential column will also determine the generic ranks, following the approach of \cite[Prop.~1]{ST}.
\newpage
\head{4. Independence on a congruence class}
Consider $P\in T(\Q)$ with $p$-integral affine coordinates reducing to $P_*$ at each of $11,19,23,37,43,83$. This set is infinite. Indeed $T(\Q_p)$ is a compact topological group by projectivity and continuity of the group law. In their product the multiples of a rational point of infinite order have distinct terms and a convergent subsequence. Thin the subsequence so that successive index gaps increase strictly. Consecutive differences then give distinct points tending to the identity. Translation by $P_*$ puts the tail in the indicated open set.

On these parameters use the integral model at the six primes
\[
       V^2=U^3-112H U^2-960H^2 U,\qquad (U,V)=(HX,H^2Y).
\]
All have good reduction, since $H$ is a unit and the roots $0,120H,-8H$ remain distinct. At $11$, $H\equiv4$ and the reduction has order $16$. Hence there is no rational $3$-torsion \cite[VII.3.1]{S}. At the other primes all denominators in the section formulas are units. Write $N$ for the group order and $G$ for the indicated point of order three. Entries in the last column are the five coefficients $m_j$ defined by
\[
                    [N/3]\,\overline P_j=[m_j]G .
\]
\begin{center}
\renewcommand{\arraystretch}{1.24}
\begin{tabular}{rrrrl}
\toprule
$p$&$H\bmod p$&$N$&$G$&$(m_1,m_2,m_3,m_4,m_5)$\\\midrule
19&12&24&$(5,2)$&$(1,-1,1,0,-1)$\\
23&19&24&$(12,18)$&$(1,1,0,1,1)$\\
37&22&48&$(16,15)$&$(0,1,-1,-1,0)$\\
43&2&48&$(40,19)$&$(1,0,-1,1,1)$\\
83&14&96&$(30,41)$&$(1,-1,0,1,1)$\\
\bottomrule
\end{tabular}
\end{center}
For instance at $19$, $(x,a,b)=(3,5,17)$ gives the five reductions in $(U,V)$ coordinates
\[
   (5,17),\quad (5,2),\quad (16,14),\quad (0,0),\quad (5,2).
\]
Three doublings give $G,-G,G,O,-G$. All counts follow by summing $1+\left(\frac{U(U-120H)(U+8H)}p\right)$ over $U$ and adding one for infinity.

The matrix has determinant $-4$. A relation modulo torsion can be divided by the gcd of its coefficients since the quotient by torsion is torsion-free. For a primitive relation the sum would be torsion of order prime to three. Its reduction has order dividing $N$ and hence $N/3$ at each of the five primes, since $3\parallel N$. Invertibility modulo three forces every coefficient to be divisible by three, a contradiction.

Each fixed squareclass $d$ requires a rational point on $d y^2=H(x)$, a smooth genus-two curve after completion. Faltings's theorem \cite{F} (see also \cite[IV, \S1]{M}) gives only finitely many such points. Since $T\to\mathbb P^1_x$ has degree four, each class occurs finitely often. This proves the infinitude assertion of Theorem~\ref{thm}. Section 6 proves the restrictions on $d$ and the sign.

At $P_*$ the squarefree representative is $-59853570$. Indeed, the four positive binary factors in $-D/2$ evaluated at $(29,47)$ are
\[
     7\cdot26^2,\quad 16\cdot677,\quad 2\cdot5\cdot421,\quad
     8\cdot3\cdot17^2.
\]
Both scripts in \texttt{anc/} reproduce the table. One uses standard Python. The other uses SageMath and also verifies the function field identities.
\newpage
\head{5. Geometric rank and a genus-three Jacobian}
\begin{prop}\label{generic}
The ranks of $E^{(H)}$ over $\Q(x)$, $\Q(x,b)$ and $\Q(T)$ are respectively $2,3,5$, unchanged over algebraically closed constants. Moreover
\[
                   \Jac(y^2=D(t))\sim_{\Q} E^3 .
\]
\end{prop}
\begin{proof}
Write $K=\Q$ or $\overline{\Q}$, and $C_F$ for the curve $y^2=F(x)$ with $F$ geometrically nonsquare. As in \cite[Rem.~2.12]{RS1},
\[
 \rk E^{(F)}(K(x))=\rk\operatorname{Hom}_K(\Jac C_F,E).
\]
Indeed the points correspond to maps $g:C_F\to E$ odd under the involution $\iota$ of the cover. Such a map induces a homomorphism on degree-zero divisor classes, sending $[P-Q]$ to $g(P)-g(Q)$. One may choose a geometric base point in the universal property \cite[III, Prop.~6.1]{M}. The homomorphism is independent of that choice and descends to $K$. Only constant maps induce zero, and a constant odd map is killed by $2$. Conversely $P\mapsto[P-\iota P]$ induces multiplication by two, since $P+\iota P$ is a fiber. Composing with any homomorphism therefore realizes twice that homomorphism.

The nonintegral $j$ excludes complex multiplication \cite[Cor.~20.13]{Su}. Thus each factor isogenous to $E$ contributes one to the Hom rank by complete reducibility \cite[I, Prop.~10.1]{M}. The sign changes of $a,b$ split $E^{(H)}(K(T))\otimes\Q$ into four character spaces, as in \cite[Lemma 2.1]{RS2}. For the character $\sigma\mapsto\sigma(c_M)/c_M$ the space comes from $E^{(F_M)}(K(x))$ by multiplying the second coordinate by $c_M/q_M$. Indeed after clearing denominators in a rational eigenvector, the character identities hold up to torsion. Another common multiple kills these errors. The first coordinate is then invariant and dividing the second by $c_M/q_M$ makes it invariant too. The inverse change recovers a point on $E^{(F_M)}$.

The genera of $C_{F_M}$ for $1,B,A,AB$ are $2,1,2,1$. For $M=1$ the pullbacks of $du/v$ are $2x\,dx/y$ and $-2\,dx/y$. The isogenies scale them by nonzero constants. Hence the map of Jacobians to $E^2$ is an isogeny by its differential. Each other character contributes at least one by its nonconstant map, settling both genus-one cases.

Write $\Jac C_{F_A}\sim_\Q E\times E'$ with $E'$ elliptic. At $31$, $F_A$ remains squarefree of degree six. We count $24$ points on $C_{F_A}$ (none at infinity) and $32$ on $E$. Good reduction passes to the Jacobian and across the isogeny. By the trace formula the traces of $E,E'$ are $0,8$ respectively \cite[III, Thm.~11.1 and proof of Cor.~12.3, IV, \S3]{M}. A geometric isogeny between $E$ and $E'$ would be defined over a number field. At a place above $31$ the two Frobenius spectra would then agree after raising to the residue degree, by the isomorphism on rational $\ell$-adic Tate modules for $\ell\ne31$. But the roots of $Z^2+31$ have $31$-adic valuation $1/2$, while $Z^2-8Z+31$ has a unit root. No common positive power can remove the discrepancy.

The contributions are therefore $2,1,1,1$. Keeping $1,B$ gives three since $\Q(x,b)=\Q(t)$ and $H/D$ is a square there. The squarefree octic $D$ gives a genus-three curve, so its Hom rank three over $\Q$ forces the claimed isogeny.
\end{proof}
This realizes the $r=3$, $\dim B=0$ alternative of \cite[Problem 6.1]{RS1}. Kuwata \cite[Exs.~3.3--3.4]{K} gives related decompositions over $\Q(\sqrt{-3})$. Here the maps are defined over $\Q$.

For comparison, \cite[Thm.~5.6(i)]{RS1} already gives $\gg X^{1/6}$ squarefree twists of rank at least three with $|d|\le X$ for our curve. Indeed translating the horizontal coordinate by $8$ gives the cubic $Z(Z-8)(Z-128)$ with full rational $2$-torsion. The point $(32,192\sqrt{-2})$ doubles to $(0,0)$ and its conjugate is its negative, so it generates a rational cyclic subgroup of order four.
\newpage
\head{6. Prime factors and root number}
Write $t=m/n$ in lowest terms, $n>0$. Set $L=3m^2+n^2$ and $J=5n^2-13m^2$. Both are positive since $J\ne0$ and $LJ=(n^2w)^2$. Their gcd divides $28$ by $5L-J=28m^2$ and $(L,m)=1$. We have $v_2(L)=0$ for opposite parities and $2$ for two odd inputs, by reduction modulo eight. If $7\nmid L$, then $J/L$ would be a square congruent to $5$ modulo $7$, impossible. The common valuation minimum at $7$ is one, so both valuations are odd. Every other odd prime dividing $L$ divides it to even order. Thus $L=7u^2$ for an integer $u$. Put
\[
 R=(5m^2+3n^2)(4m^2-mn+n^2)(4m^2+mn+n^2).
\]
As $n^8D(m/n)=-2LR$, the twist is represented by $-2s$ where $s$ is the positive squarefree part of $7R$.

We have $7\nmid R$ by $n^2\equiv-3m^2\bmod7$. Also $3\nmid n$ since otherwise $v_3(L)=1$, and $5\nmid m$ since $7$ is nonsquare modulo $5$. If $3\mid m$, the first factor of $R$ has valuation one at $3$. Otherwise exactly one of the last two vanishes modulo $3$. If $5\mid n$, the first factor has valuation one at $5$. Otherwise $m^2/n^2\equiv4\bmod5$ by $L=7u^2$, so exactly one of the last two vanishes modulo $5$. In each case the other factors are units and a vanishing last factor has valuation one by
$4(4m^2\pm mn+n^2)=(2n\pm m)^2+15m^2$.
Every prime outside $2,3,5,7$ dividing $R$ splits in $\Q(\sqrt{-15})$ by the discriminants $-60,-15,-15$.

For clarity at $2$, $m$ must be odd by $L=7u^2$ modulo eight. Substitution gives
\[
 R=(21u^2-4m^2)(4m^4+7m^2u^2+49u^4).
\]
If $n$ is even then $n^2\equiv4\bmod 8$, hence $m^2\equiv u^2\bmod16$ and $R\equiv12\bmod16$. Otherwise $u=2a$ with $a$ odd. For $m^2,a^2\in\{1,9\}\bmod16$, the factors of $R/256$ are
$(21a^2-m^2)/4$ and $(m^4+7m^2a^2+196a^4)/4$. Their residues modulo four are $(1,3)$ for equal square residues and $(3,1)$ otherwise. Hence $v_2(R)$ is $2$ or $8$, with odd part $3\bmod4$. Removing odd squares from seven times this odd part gives $s\equiv1\bmod4$. Thus $s=105k$ with $k$ as in Theorem~\ref{thm} and $-2s$ is squarefree.

\begin{prop}
Every rational parameter on $T$ gives a twist of global root number $-1$.
\end{prop}
\begin{proof}
The substitution $X=-8x$, $Y=16y$ puts $E^{(-2)}$ in the form $y^2=x(x-1)(x+15)$. Taking $x=4U+1$, $y=8V+4U$ gives $V^2+UV=U^3+4U^2+U$. Completing the square, twisting by $s$ and reversing the completion gives a model of $E^{(-2s)}$,
\[
 V^2+UV=U^3+\frac{17s-1}{4}U^2+s^2U,\quad
 c_4=241s^2,\quad \Delta=225s^6.
\]
Since $s\equiv1\bmod4$ this is integral, with good reduction outside $s$, including at $2$. At $p\mid s$, $v_p(\Delta)$ is $8$ for $3,5$ and $6$ otherwise. The model is minimal since these valuations are below $12$, and the reduction is additive since $p\mid c_4$ \cite[VII.5.1]{S}. Over $\Q_p(\sqrt{s})$ it becomes the model for $s=1$ up to isomorphism. That curve has multiplicative reduction at $3,5$ and good reduction at the remaining $p\mid s$.

Thus \cite[Thm.~3.1(2)]{CCH} applies at $3,5$ and \cite[Thm.~3.1(1)]{CCH} with $e=12/\gcd(6,12)=2$ elsewhere on $s$. Both give the local sign $\bigl(\frac{-1}p\bigr)$. Good primes contribute $+1$ and infinity contributes $-1$. Hence the product is $-1$ since $s\equiv1\bmod4$.
\end{proof}
\newpage
\head{7. Specialization and a count at rank three}
\begin{prop}
The five points are independent for all but finitely many parameters in $T(\Q)$.
\end{prop}
\begin{proof}
Let $C$ be obtained from $T$ by adjoining $h$ with $h^2=H$. By Section 2 it is geometrically connected and $x:C\to\mathbb P^1$ has degree eight. Untwisting the sections gives maps $g_j=(X_j,hY_j):C\to E$. We claim
\[
          \deg\Big(\sum_{j=1}^5 m_jg_j\Big)
              =8(m_1^2+2m_2^2+m_3^2+m_4^2+m_5^2)
              \qquad (m_j\in\Z).
\]
Indeed, for an invariant differential $\omega$ on $E$, integration of $i\omega\wedge\overline\omega$ gives $\deg g=\|g^*\omega\|^2/\|\omega\|^2$ for this area norm, taking degree zero for constants. Pullback is additive in the map by invariance of $\omega$. The norm is invariant under automorphisms of the source. Distinct characters of the sign changes of $a,b$ therefore give orthogonal differentials. The first two maps factor through $C_H$. On that curve $(x,h)\mapsto(-x,h)$ fixes the first map and negates the second, proving orthogonality there and hence after pullback, which scales inner products by four. Finally, the rational functions $X_j$ of $x$ in Section 3 have degrees $2,4,2,2,2$ after cancellation. As $X:E\to\mathbb P^1$ has degree two, the five degrees are $8,16,8,8,8$, as claimed.

Let $h_{\rm abs}$ denote absolute logarithmic height and put $h_0(P)=h_{\rm abs}(x(P))/8$. For each fixed nonconstant $g:C\to E$,
\[
 \widehat h_E(g(P))=\tfrac12 h_{\rm abs}(X(g(P)))+O(1)
                   =\deg(g)h_0(P)+o(h_0(P))\quad(h_0(P)\to\infty).
\]
The first equality uses the N\'eron--Tate normalization \cite[VIII.9.3]{S}. For the second, the divisor
$\frac12(X\circ g)^*(\infty)-\frac{\deg g}{8}x^*(\infty)$
has degree zero. Adding either sign of this divisor to $\epsilon x^*(\infty)$ for any rational $\epsilon>0$ gives positive degree, hence an ample rational divisor. After clearing denominators the associated heights are bounded below, giving the stated estimate by functoriality and additivity \cite[slides 4--5]{Ab}.

Apply this to each $g_i$ and each $g_i+g_j$ for $i<j$. Using the pairing $(\widehat h(P+Q)-\widehat h(P)-\widehat h(Q))/2$, the height matrix divided by $h_0(P)$ tends to $\operatorname{diag}(8,16,8,8,8)$. It is positive definite for large height. Above $T(\Q)$ the values of $x$ are rational, so bounded height gives finitely many such $x$ and the fibers are finite. Untwisting preserves all integral relations.
\end{proof}

\noindent\textbf{The intermediate family.}
The rank-three estimate in \cite[Thm.~5.1(ii)]{RS1} applies to $D$ by Proposition~\ref{generic}, as all irreducible factors are quadratic. In fact,
\[
 \#\{d\text{ squarefree}:-X\le d<0,\ \rk E^{(d)}(\Q)\ge3\}\gg X^{1/4}.
\]
To see the sign restriction directly, $n^8D(m/n)$ is a negative definite integral binary octic of nonzero discriminant. Its value $-6$ at $(0,1)$ rules out a fixed square divisor. By \cite[Thm.~1.1]{SX} with $d=8$, $r=k=2$, it represents $\gg X^{1/4}$ distinct squarefree integers of absolute value at most $X$. Each representation is primitive. The first three maps descend to $C_D$, with degrees and degree pairing divided by two since $C\to C_D$ has degree two. The same height argument with $t$ in place of $x$ and divisor degree two in place of eight leaves finitely many exceptional rational slopes, costing only finitely many values. This count does not require a lift to $T$.
\newpage
\begingroup
\renewcommand{\refname}{\color{ink}References}

\endgroup

\begin{thebibliography}{99}
\setlength{\itemsep}{5pt}
\bibitem{Ab} D. Abramovich, \href{https://www.math.brown.edu/dabramov/MA/s1516/254/MA254-Heights-varieties.pdf}{Heights on varieties}, MA 254, Diophantine Geometry, Brown University, 29 January 2016.
\bibitem{AL} P. M. Aronow and P. Lopatto, \href{https://hexagonmath.org/2610.00198v1}{Infinitely many elliptic curves of exact ranks five, six, and seven}, Hexagon 2610.00198v1 (2026).
\bibitem{CCH} B. Conrad, K. Conrad and H. Helfgott, \href{https://doi.org/10.1016/j.aim.2005.06.013}{Root numbers and ranks in positive characteristic}, Adv. Math. \textbf{198} (2005), 684--731. \href{https://math.stanford.edu/~conrad/papers/rootnumberfinal.pdf}{Authors' copy}.
\bibitem{DP} A. Dujella and J. C. Peral, Elliptic curves with torsion $\Z/5\Z$: exact rank four over $\Q(k)$ and rank at least five infinitely often, \href{https://arxiv.org/abs/2611.28977v2}{arXiv:2611.28977v2} (2026).
\bibitem{F} G. Faltings, \href{https://doi.org/10.1007/BF01388432}{Endlichkeitss\"atze f\"ur abelsche Variet\"aten \"uber Zahlk\"orpern}, Invent. Math. \textbf{73} (1983), 349--366. \href{https://doi.org/10.1007/BF01388572}{Erratum}, ibid. \textbf{75} (1984), 381.
\bibitem{K} M. Kuwata, \href{https://www.math.okayama-u.ac.jp/mjou/mjou47/_08_Kuwata.pdf}{Quadratic twists of an elliptic curve and maps from a hyperelliptic curve}, Math. J. Okayama Univ. \textbf{47} (2005), 85--97.
\bibitem{Me} J.-F. Mestre, \href{https://doi.org/10.1016/S0764-4442(98)80166-3}{Rang de certaines familles de courbes elliptiques d'invariant donn\'e}, C. R. Acad. Sci. Paris S\'er. I Math. \textbf{327} (1998), 763--764.
\bibitem{M} J. S. Milne, \href{https://www.jmilne.org/math/CourseNotes/AV.pdf}{Abelian Varieties}, course notes, version 2.0, 16 March 2008.
\bibitem{PPVW} J. Park, B. Poonen, J. Voight and M. M. Wood, \href{https://doi.org/10.4171/JEMS/893}{A heuristic for boundedness of ranks of elliptic curves}, J. Eur. Math. Soc. \textbf{21} (2019), 2859--2903. \href{https://arxiv.org/abs/1602.01431v3}{arXiv:1602.01431v3}.
\bibitem{RS1} K. Rubin and A. Silverberg, \href{https://www.math.uci.edu/~asilverb/bibliography/ranksQt.pdf}{Rank frequencies for quadratic twists of elliptic curves}, Experiment. Math. \textbf{10} (2001), 559--569. DOI 10.1080/10586458.2001.10504676. Numbering follows \href{https://arxiv.org/abs/math/0010056v3}{arXiv:math/0010056v3}.
\bibitem{RS2} K. Rubin and A. Silverberg, \href{https://doi.org/10.1017/CBO9780511735158.009}{Twists of elliptic curves of rank at least four}, in \emph{Ranks of Elliptic Curves and Random Matrix Theory}, Cambridge University Press, 2007, 177--188. \href{https://www.math.uci.edu/~asilverb/bibliography/rankfour.pdf}{Authors' copy}.
\bibitem{S} J. H. Silverman, \href{https://doi.org/10.1007/978-0-387-09494-6}{The Arithmetic of Elliptic Curves}, second ed., Graduate Texts in Mathematics \textbf{106}, Springer, 2009.
\bibitem{ST} C. L. Stewart and J. Top, \href{https://www.math.rug.nl/~top/StewartTop.pdf}{On ranks of twists of elliptic curves and power-free values of binary forms}, J. Amer. Math. Soc. \textbf{8} (1995), 943--973. DOI 10.1090/S0894-0347-1995-1290234-5.
\bibitem{SX} C. L. Stewart and S. Y. Xiao, \href{https://doi.org/10.4171/RMI/1213}{On the representation of $k$-free integers by binary forms}, Rev. Mat. Iberoam. \textbf{37} (2021), 723--748. \href{https://arxiv.org/abs/1612.00487v2}{arXiv:1612.00487v2}.
\bibitem{Su} A. V. Sutherland, \href{https://math.mit.edu/classes/18.783/2023/LectureNotes20.pdf}{The Hilbert class polynomial}, MIT 18.783, Elliptic Curves, Lecture 20, 21 November 2023.
\end{thebibliography}
\end{document}